\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\usepackage{graphicx}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\cP}{\mathcal P}\newcommand{\M}{\mathcal M}
\newcommand{\cx}{\preceq_{\mathrm{cx}}}\newcommand{\law}{\mathcal L}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\DeclareMathOperator{\MCov}{MCov}\DeclareMathOperator{\bary}{bary}
\DeclareMathOperator{\supp}{supp}\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\aff}{aff}\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\ri}{ri}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\hypersetup{pdftitle={General-reference Bass martingales: existence, domains and stability},pdfauthor={Eren Ercan}}
\title{General-reference Bass martingales:\\ existence, domains and stability}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{11 December 2026}
\begin{document}
\begin{abstract}
Full convex support of a second-moment reference law is exactly the condition for universal existence of globally finite convex potentials in the generalized Bass problem. One point as initial law and a Gaussian terminal law detect necessity, even for unrestricted latent laws and randomized subgradient allocations. For every reference, including atomic laws, one extended potential and one shift represent all maximal-covariance optimizers of an irreducible second-moment pair with full terminal affine span. We prove the full relaxed dual certificate, identify exact potential domains for one-point starts, and give an integrable-latent criterion for optimality.

An exact positive product component gives stability when both endpoint marginals vary. For compact initial support, full terminal affine span and finite $p$th moments, every prescribed martingale admits adapted $W_p$ approximants along every prescribed converging initial coupling. The perturbed pairs may be reducible and unbounded. The construction retains complete histories and gives finite-horizon approximation and stability of transport values. When the limiting reference is absolutely continuous, simultaneous $W_2$ perturbations of both endpoints and the reference make every asymptotically optimal coupling converge in adapted $W_2$ to the unique limiting optimizer; the reference approximants may be atomic. An exact example shows why the corresponding upper Hausdorff assertion for all feasible martingales fails. The existence and interior stability results are retained from the September manuscript, with complete proofs and their distinct hypotheses made explicit.
\end{abstract}
\maketitle
\section{Introduction}
A generalized Bass martingale realizes a prescribed martingale transition by translating one reference law and applying one convex gradient. The reference can have bounded support, and the terminal law can have unbounded support. In that case the domain of the convex potential becomes part of the existence problem. Its conjugate gives both the correct domain criterion and a common representation of all optimal conditional allocations. Stability asks whether these conditional allocations persist when the data change. A positive product component of one feasible martingale supplies a reserve that corrects every conditional mean and the terminal marginal simultaneously. Strict concavity of maximal covariance then gives convergence of the optimal conditional laws.

Let $\mathcal P_2(\R^d)$ denote probability laws with finite second moment, and write $m_2(p)=\int|y|^2p(dy)$. For $p,q\in\mathcal P_2(\R^d)$ set
\[
 \MCov(p,q)=\sup_{\lambda\in\Pi(p,q)}\int y\cdot w\,\lambda(dy,dw).
\]
If $\pi(dx,dy)=\mu(dx)\pi_x(dy)$ is a martingale coupling, then $\bary(\pi_x)=x$ almost surely. Write $\mathcal M(\mu,\nu)$ for these couplings and
\begin{equation}\label{QB-eq:primal}
 P_q(\mu,\nu)=\sup_{\pi\in\mathcal M(\mu,\nu)}
 \int\MCov(\pi_x,q)\,\mu(dx).
\end{equation}
A convex-order pair $\mu\cx\nu$ is \emph{irreducible} if every pair of Borel sets of positive marginal mass is joined with positive mass by some martingale coupling. The common-potential theorem assumes full terminal affine span. The compact-support criterion and the integrability certificate below do not require that assumption.

For a proper lower-semicontinuous convex function $\psi$, define
\begin{equation}\label{QB-eq:Phi}
 \Phi_\psi(x)=\inf_{\substack{p\in\mathcal P_2(\R^d)\\\bary(p)=x}}
 \left\{\int\psi\,dp-\MCov(p,q)\right\},
\end{equation}
assigning value $+\infty$ to competitors of infinite $\psi$ integral. All convex functions used here have an affine lower bound, so their integrals against first-moment laws are defined. For a martingale coupling $\pi$, the relaxed evaluation is the conditional difference
\begin{equation}\label{QB-eq:relaxedevaluation}
 \mathcal E_q(\pi,\psi)=\int\left[\int\psi\,d\pi_x-\Phi_\psi(x)\right]\mu(dx).
\end{equation}
The next theorem makes this expression finite without requiring the two separate global integrals to be finite.

\begin{maintheorem}[A common potential and a complete relaxed certificate]\label{QB-thm:arbitrary}
Let $\mu,\nu,q\in\mathcal P_2(\R^d)$, let $\mu\cx\nu$ be irreducible and assume $\aff\supp\nu=\R^d$. Put $C=\overline{\conv}\supp\nu$ and $I=\operatorname{int}C$. There are a nonnegative proper lower-semicontinuous convex $\psi$, finite on $I$, and a Borel map $a$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Phi_\psi$ is finite on $I$, $\mu(I)=1$, and
\begin{equation}\label{QB-eq:fullrelaxed}
 \sup_{\pi\in\mathcal M(\mu,\nu)}\mathcal E_q(\pi,\psi)=P_q(\mu,\nu).
\end{equation}
For every $\pi\in\mathcal M(\mu,\nu)$, its conditional $\psi$ integrals are finite almost surely. Every primal optimizer attains equality in \eqref{QB-eq:fullrelaxed}.
\item Set $v=\psi^*$. Every primal optimizer admits a lift $(X,Y,W)$ such that
\begin{equation}\label{QB-eq:commonrepresentation}
 (X,Y)\sim\pi,\quad W\sim q,\quad W\perp X,\quad
 Y\in\partial v(a(X)+W)\quad\text{almost surely}.
\end{equation}
The same potential $v$ and shift $a$ serve every optimizer. The potential is finite on $\R^d$ if $\overline{\conv}\supp q=\R^d$ or if $\supp\nu$ is compact.
\item If $q$ gives no mass to Borel sets of Hausdorff dimension at most $d-1$, the optimizer is unique and
\begin{equation}\label{QB-eq:representation}
 \pi_x^q=(\nabla v(a(x)+\cdot))_\#q,\qquad
 \int\nabla v(a(x)+w)q(dw)=x.
\end{equation}
With $\alpha=a_\#\mu$ and $g(z)=\int\nabla v(z+w)q(dw)$ on its $\alpha$-full domain,
\begin{equation}\label{QB-eq:Bass}
 g_\#\alpha=\mu,\qquad(\nabla v)_\#(\alpha*q)=\nu.
\end{equation}
\end{enumerate}
\end{maintheorem}

The latent law $\alpha$ need not have a second moment. The terminal gradient has second moment exactly $m_2(\nu)$. Atomic references are covered by the subgradient statement, where randomization at a reference atom may be necessary.

\begin{maintheorem}[The exact universal support criterion]\label{R24-thm:q-Bass-universal}
For an arbitrary $q\in\mathcal P_2(\R^d)$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\overline{\conv}\supp q=\R^d$.
\item For every irreducible second-moment pair with full terminal affine span, the common potential in Theorem~\ref{QB-thm:arbitrary} can be chosen finite everywhere.
\item There are a finite convex $v$ and random variables $(Z,W,Y)$ with $W\sim q$, $Y\sim\gamma_d$, $W\perp Z$, $\E[Y\mid Z]=0$, and $Y\in\partial v(Z+W)$ almost surely.
\end{enumerate}
There is no integrability or support restriction on the latent law in \textup{(iii)}. For references satisfying the nondegeneracy condition in Theorem~\ref{QB-thm:arbitrary}\textup{(iii)}, the same support criterion characterizes globally finite $q$-Bass existence for every such endpoint pair. The construction in that theorem gives the variational optimizer.
\end{maintheorem}

\begin{table}[ht]
\centering\small
\caption{Existence, potential domains and stability. The stability statements retain the exact product-component hypothesis of Section~\ref{AS-sec:stability}.}\label{QB-tab:results}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.28\textwidth}>{\raggedright\arraybackslash}p{.51\textwidth}>{\raggedright\arraybackslash}p{.12\textwidth}@{}}
\toprule
Setting & Conclusion & Result\\\midrule
Arbitrary $q\in\mathcal P_2$ & One extended potential and shift for every optimizer; full relaxed dual certificate & Theorem~\ref{QB-thm:arbitrary}\\[3pt]
Full convex reference support & Universal globally finite potential; a single Gaussian terminal test is equivalent & Theorem~\ref{R24-thm:q-Bass-universal}\\[3pt]
One-point start, $\nu\sim\mathrm{Leb}$ & Closed effective potential domain equals closed convex reference support & Theorem~\ref{QB-thm:exactdomain}\\[3pt]
Compact reference support & A finite potential exists exactly when the one-point terminal target is compact, including atomic references & Corollary~\ref{QB-cor:compactatomic}\\[3pt]
Square-integrable latent law & Every proper-convex subgradient representation is variationally optimal & Theorem~\ref{QB-thm:integrablelatent}\\[3pt]
Compact initial support, full terminal span and a positive product component & Every martingale has adapted $W_p$ approximants under both-marginal perturbations, along every prescribed initial coupling & Theorem~\ref{AS-thm:main}\\[3pt]
Each adjacent pair has the interior reserve & History-preserving finite-horizon approximation; ordinary $W_p$ Hausdorff and transport-value stability & Corollaries\newline\ref{AS-cor:history}, \ref{AS-cor:optimization}\\[3pt]
Both endpoints and the reference vary in $W_2$ & Every asymptotically optimal coupling converges in adapted $W_2$ when the limiting reference is absolutely continuous; atomic approximants are allowed & Corollary~\ref{AS-cor:three-laws}\\[3pt]
All feasible martingales & Adapted upper Hausdorff convergence can fail even for an irreducible interior limiting pair & Example~\ref{AS-ex:upper}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Previous results and the scope of the formulation}
Tschiderer introduced $q$-Bass martingales, proved maximal-covariance duality and primal uniqueness under the reference nondegeneracy condition above, and conjectured existence for irreducible pairs under suitable reference assumptions \cite{QB-Tsch}. His Definition~1.3 requires a convex potential finite on all of $\R^d$. Theorem~\ref{R24-thm:q-Bass-universal} identifies the exact universal support condition in that formulation. The stronger generating conditions in his Definition~1.4, including global finiteness of an averaged potential, are separate: our averaged potential is proved finite on the selected latent set.

Acciaio--Marini prove one-dimensional existence for first-moment endpoint laws and every absolutely continuous reference, with no moment assumption on the reference \cite[Theorem~1.1]{QB-AM}. Their formulation uses a monotone map on its relevant support. The present second-moment variational theorem holds in every dimension and includes atomic reference allocations. The distinction between a map on the relevant support and a globally finite convex potential is explicit in Example~\ref{QB-ex:domain}.

The full marginal-stability argument appears in \cite[Theorem~11.13, Lemma~11.14, Corollaries~11.15 and~11.17--11.18, and Example~11.19]{Ercan}. Section~\ref{AS-sec:stability} reproduces this complete proof chain. The exact reserve also gives an outward-dilation characterization. Its approximation theorem covers every prescribed limiting martingale, while convergence of arbitrary near-optimal kernels uses the separate strict-concavity argument. No uniform bound on latent variables and no terminal log-concavity are needed for these stability statements.

The common-potential theorem and the universal finite-potential criterion appeared in \cite[Theorems~17.1, 17.2 and~17.12]{Ercan}. We give their complete proof chain, including the supremum-over-all-couplings statement \eqref{QB-eq:fullrelaxed}. Theorem~\ref{QB-thm:exactdomain} identifies the exact closed potential domain, Corollary~\ref{QB-cor:compactatomic} removes reference nondegeneracy and terminal affine-span assumptions from the compact-support criterion, and Theorem~\ref{QB-thm:integrablelatent} extends the square-integrable latent optimality certificate to arbitrary references and extended potentials.

This last distinction is necessary because a formal Bass representation can fail to be optimal. Beiglb\"ock--Hasenbichler--Pammer give Gaussian-reference examples in dimensions at least two and formulate relaxed duality using the supremum over all martingale couplings \cite{BHP}. Equality along one represented coupling is weaker than \eqref{QB-eq:fullrelaxed}. We prove that full certificate directly from the minimizing sequence and give an independent integrability criterion for arbitrary represented couplings in Section~\ref{QB-sec:optimality}.

The proofs of existence and adapted stability use separate compactness arguments. Sections~\ref{QB-sec:compactness}--\ref{QB-sec:common} construct a common potential from conditional dual attainment. Section~\ref{AS-sec:stability} regularizes a prescribed martingale kernel by a finite-rank correction, and needs only $p$th moments. Corollary~\ref{AS-cor:three-laws} combines the latter construction with strict covariance concavity. This division also separates the present qualitative stability theory from the quantitative latent-flow estimates in the companion paper \cite{ErcanFlow}: a common bounded latent region permits rates there, while the theorem here permits arbitrary converging endpoint sequences under its exact interior reserve.

\section{Duality and compactness of the potentials}\label{QB-sec:compactness}
Translation of $q$ changes $\MCov(p,q)$ by an affine function of
$\bary(p)$, so it changes $P_q$ by a constant and does not change its
optimizer. We henceforth center $q$; a translation of $a$ restores the
original reference at the end.

For a finite convex function $f$ of quadratic growth with a positive quadratic lower bound, put $D_q(f)=\int f\,d\nu-\int\Phi_f\,d\mu$. All such integrals below are finite.
Tschiderer's duality theorem and convexification proposition give
\begin{equation}\label{QB-eq:known-duality}
 P_q(\mu,\nu)=\inf_f D_q(f),
\end{equation}
where the infimum may be taken over finite convex functions satisfying
$\ell+|y|^2/2\le f(y)\le A+K|y|^2$ for constants depending on $f$
\cite[Propositions 2.1 and 2.3]{QB-Tsch}. For nondegenerate $q$, the primal optimizer is unique.
We use this result, including its exact class of minimizing sequences,
as an input. Affine normalization preserves $D_q$ even when it changes
the constants in a particular quadratic lower bound.

\begin{proposition}[Duality before the nondegeneracy assumption]\label{QB-prop:all-duality}
For every centered $q\in\cP_2(\R^d)$, including atomic references, the
primal value is finite and attained, and \eqref{QB-eq:known-duality} holds
with the same convex quadratic class. Only the uniqueness assertion
requires the nondegeneracy assumption.
\end{proposition}
\begin{proof}
Use the weak cost
\[
 C(x,p)=\begin{cases}
 \tfrac12 W_2^2(p,q)-\tfrac12m_2(q),&\bary(p)=x,\\
 +\infty,&\bary(p)\ne x.
 \end{cases}
\]
It is bounded below, jointly lower semicontinuous on
$\R^d\times\cP_2(\R^d)$, and convex in $p$. The weak-transport existence
and duality theorem \cite[Theorems 1.2--1.3]{QB-BBP} therefore applies.
Subtracting the fixed terminal second moment gives exactly the duality
in \eqref{QB-eq:Phi}, initially for continuous quadratic functions. This
is the proof of \cite[Proposition 2.1]{QB-Tsch} with its strict-convexity
uniqueness step omitted.

Convexification also uses no nondegeneracy. If $f$ is in that quadratic
class and $h=\conv f$, choose measurably, for each $y$, a probability
$r_y$ with mean $y$ and
$\int f\,dr_y\le h(y)+\epsilon$. For a competitor $p$, its spread
$\bar p=\int r_y\,p(dy)$ has the same mean, belongs to $\cP_2$ by the
quadratic lower bound on $f$, and satisfies
$\int f\,d\bar p\le\int h\,dp+\epsilon$.
Also $\MCov(\bar p,q)\ge\MCov(p,q)$: couple $p$ optimally to $q$ and
then apply the mean-preserving kernel $r_y$ conditionally, preserving
its covariance with the reference. It follows that
$\Phi_f\le\Phi_h+\epsilon$, while $h\le f$ gives the reverse inequality.
Letting $\epsilon\downarrow0$ gives $\Phi_f=\Phi_h$ and
$D_q(h)\le D_q(f)$. This proves the convex restriction and the proposition.
\end{proof}

For clarity, the elementary properties used below are
\begin{equation}\label{QB-eq:basic}
 \Phi_f(x)\le f(x),\qquad
 D_q(f+\ell)=D_q(f),\qquad
 D_q((1-t)f+th)\le(1-t)D_q(f)+tD_q(h)
\end{equation}
for affine $\ell$. The first inequality uses $p=\delta_x$ and centered
$q$. The second uses the mean constraint. The third follows because
$\Phi_f$ is an infimum of functions linear in $f$.

\begin{lemma}[A common conditional support]\label{QB-lem:span}
For an irreducible pair there is $\bar\pi\in\mathcal M(\mu,\nu)$ such that
\[
 \supp\bar\pi_x=\supp\nu\quad\text{for }\mu\text{-almost every }x.
\]
Consequently, if $C=\overline{\conv}\supp\nu$ and $I=\operatorname{int}C$,
then $\mu(I)=1$ and $\overline{\conv}\supp\bar\pi_x=C$ almost surely.
\end{lemma}
\begin{proof}
Fix a Borel $B$ with $\nu(B)>0$. For $\pi\in\mathcal M(\mu,\nu)$ write
$A_\pi=\{x:\pi_x(B)>0\}$. The supremum of $\mu(A_\pi)$ is attained by
a countable convex mixture of a sequence approaching the supremum,
since the positive set of a mixture is the union of the positive sets.
If its complement $A$ had positive $\mu$-measure, irreducibility would
give another coupling with positive mass on $A\times B$. Mixing in
that coupling would increase the supremum, a contradiction. Thus there
is a coupling for which $\pi_x(B)>0$ almost surely.

Apply this construction to the countable family of rational open balls
having positive $\nu$-mass, and take another countable convex mixture.
For a common full-measure set of $x$, every such ball has positive
conditional mass. The conditional law is also concentrated on
$\supp\nu$ almost surely. This proves the support identity. A probability
with full convex support $C$ and finite first moment has barycenter in
$I$: otherwise a supporting hyperplane at that barycenter would force
its whole mass onto that hyperplane. The martingale identity gives
$\mu(I)=1$.
\end{proof}

\begin{lemma}[Continuity of maximal covariance]\label{QB-lem:MCov}
For $p,p',q,q'\in\cP_2(\R^d)$,
\begin{align*}
 |\MCov(p,q)-\MCov(p',q)|&\le\sqrt{m_2(q)}\,W_2(p,p'),\\
 |\MCov(p,q)-\MCov(p,q')|&\le\sqrt{m_2(p)}\,W_2(q,q').
\end{align*}
Moreover, $p\mapsto\MCov(p,q)$ is concave. It is strictly concave when
$q$ gives no mass to sets of Hausdorff dimension at most $d-1$.
\end{lemma}
\begin{proof}
Glue an optimal covariance coupling to an optimal $W_2$ coupling of the
changed marginal and use Cauchy--Schwarz; interchanging the two measures
gives the absolute-value bounds. Mixtures of covariance couplings prove
concavity. In an equality case for two distinct $p$'s, the mixture of
their optimal couplings from $q$ would again be optimal. Brenier's
theorem makes an optimal coupling from this $q$ a unique deterministic
gradient map. The two component maps must agree $q$-almost surely, which
forces the two $p$'s to coincide. This is also the strictness argument in
\cite[Proposition 2.1]{QB-Tsch}.
\end{proof}

\subsection{Compactness from the Jensen gap}
The next lemma isolates the part of convex dual compactness that uses
only the martingale geometry. Its argument follows the conditional
convex-function compactness mechanism in \cite[Section 7]{CM-Bass}.
We include it because the absence of any Gaussian hypothesis is essential.

\begin{lemma}[Interior compactness]\label{QB-lem:compactness}
Let $q\in\cP_2$ be centered, with no nondegeneracy assumption.
Let $(f_n)$ be a finite convex minimizing sequence for
\eqref{QB-eq:known-duality}. There are convex averages, a subsequence,
and affine functions which may be subtracted, after which
\[
 f_n\ge0,\qquad f_n(x_0)=0\quad\text{for one }x_0\in I,
\]
and $f_n$ converges uniformly on compact subsets of $I$ to a finite convex
function $\psi_I$. There is a proper lower-semicontinuous convex extension
$\psi$ with $\psi\ge0$, $\psi|_I=\psi_I$, and $\dom\psi\subset C$, such that
\begin{equation}\label{QB-eq:boundary-liminf}
 \psi(y)\le\liminf_n f_n(y)\qquad(y\in C).
\end{equation}
The modified sequence still satisfies $D_q(f_n)\to P_q$.
\end{lemma}
\begin{proof}
Let $\bar\pi$ be given by Lemma~\ref{QB-lem:span}. Its conditional Jensen
gaps are
\[
 J_n(x)=\int f_n(y)\,\bar\pi_x(dy)-f_n(x)\ge0.
\]
They satisfy
\[
 \int J_n\,d\mu
 =\int f_n\,d\nu-\int f_n\,d\mu
 \le D_q(f_n).
\]
Thus $(J_n)$ is bounded in $L^1(\mu)$. The Koml\'os subsequence theorem
\cite{QB-Komlos} gives a subsequence whose Ces\`aro means converge to
a finite value almost surely. Replace $f_n$ by the corresponding means.
Convexity of $D_q$ and weak duality show that the new sequence is still
minimizing. For almost every $x$, $\sup_n J_n(x)<\infty$.

Choose one such $x_0\in I$ with conditional convex support $C$, and choose
$s_n\in\partial f_n(x_0)$. Subtract
$f_n(x_0)+\ip{s_n}{y-x_0}$. Then $f_n\ge0$, $f_n(x_0)=0$, and
\[
 \sup_n\int f_n(y)\,\bar\pi_{x_0}(dy)=\sup_n J_n(x_0)<\infty.
\]
For a compact $K\subset I$, put
\[
 \delta_K=\inf_{|e|=1}\bar\pi_{x_0}
  \{y:\ip{e}{y}>\sup_{z\in K}\ip{e}{z}\}.
\]
This number is positive. Each direction has positive mass beyond the
supporting level of $K$, since $K$ is inside the full convex support.
The probability of this strict halfspace is lower semicontinuous in
$e$, so compactness of the sphere makes the infimum positive.

For $z\in K$ take a subgradient of $f_n$ at $z$. If it is nonzero, the
supporting affine function gives $f_n(y)\ge f_n(z)$ on the corresponding
halfspace in the preceding display. If it is zero, $f_n(z)=0$ because
$f_n(x_0)=0$. Hence
\[
 \sup_{z\in K}f_n(z)\le
 \delta_K^{-1}\int f_n\,d\bar\pi_{x_0}.
\]
Local bounds for convex functions give local equicontinuity on the
interior. A diagonal Arzel\`a--Ascoli argument proves local uniform
convergence on $I$.

Take the lower-semicontinuous convex extension of $\psi_I$ to $C$, with
value $+\infty$ outside $C$. For $y\in C$ and $0<t<1$, convexity gives $f_n(y)\ge t^{-1} f_n((1-t)x_0+ty)$. First let $n\to\infty$, then $t\uparrow1$. The radial limit is exactly the
lower-semicontinuous extension $\psi(y)$. This proves
\eqref{QB-eq:boundary-liminf}, including points at which the limit is
infinite. Affine invariance preserves the minimizing property.
\end{proof}

The use of the integral Jensen gap is important. It bounds the full
convex function after one affine normalization, although the dual
minimizers need not have an integrable global limit under $\nu$.
Conditional integrability of that limit will follow from the optimality
gap, before any conjugate is used.

\section{Conditional and relaxed dual attainment}\label{QB-sec:attainment}
The limiting dual must compare against laws on the boundary of the terminal convex hull and against unbounded laws, while retaining the prescribed mean exactly. Contracting a competitor toward its own mean moves its support into the interior. Conditional expectations on finite partitions then discretize it without changing that mean. Convexity bounds the dual integrals throughout, and lower semicontinuity identifies their limit. These two operations preserve the constraint needed to test conditional optimality.

\begin{lemma}[Recovery by compact interior competitors]\label{QB-lem:recovery}
Let $C$ be closed convex with nonempty interior $I$, let $x\in I$, and
let $\psi\ge0$ be proper lower-semicontinuous convex, finite on $I$, with
$\dom\psi\subset C$. If $p\in\cP_2(\R^d)$ has mean $x$ and
$\int\psi\,dp<\infty$, there are finitely supported probability measures
$p_j$ in $I$ with mean $x$ such that
\[
 W_2(p_j,p)\longrightarrow0,\qquad
 \int\psi\,dp_j\longrightarrow\int\psi\,dp.
\]
Consequently $\MCov(p_j,q)\to\MCov(p,q)$ for every $q\in\cP_2$.
\end{lemma}
\begin{proof}
For $Y\sim p$ and $0<\lambda<1$ set
$Y_\lambda=x+\lambda(Y-x)$. Its mean is $x$ and it belongs to $I$ almost
surely. Convexity gives $0\le\psi(Y_\lambda)\le(1-\lambda)\psi(x)+\lambda\psi(Y)$. As $\lambda\uparrow1$, radial lower semicontinuity and convexity give
$\psi(Y_\lambda)\to\psi(Y)$, while $Y_\lambda\to Y$ in $L^2$.
Dominated convergence gives convergence of the $\psi$ integrals.

For fixed $\lambda$, choose increasing finite measurable partitions
generating $\sigma(Y_\lambda)$ and let $Y_{\lambda,j}$ be the corresponding
conditional expectations. These have finite support, mean $x$, and
converge to $Y_\lambda$ in $L^2$ and almost surely. Each of their values
is in $I$. Indeed a barycenter of a probability carried by an open
convex set with finite first moment belongs to that set, by the
supporting-hyperplane argument. Conditional Jensen gives
$\E\psi(Y_{\lambda,j})\le\E\psi(Y_\lambda)$. Continuity of $\psi$ in $I$
and Fatou's lemma give the reverse limiting inequality. Diagonalization
in $\lambda,j$ proves the claim. The covariance assertion follows from
Lemma~\ref{QB-lem:MCov}.
\end{proof}

The same normalized minimizing sequence is used for every primal optimizer. Its conditional optimality gaps are nonnegative and their integral tends to zero. Their almost-sure vanishing, together with the recovery lemma, gives conditional attainment for any chosen optimizer. This is why the eventual potential and shift can be common to all optimizers even when the driver has atoms.

\begin{theorem}[Conditional attainment]\label{QB-thm:attainment}
Let $q\in\cP_2$ be centered and let $\pi^q$ be any primal optimizer.
The function $\psi$ obtained
in Lemma~\ref{QB-lem:compactness} satisfies, for $\mu$-almost every $x$,
\begin{equation}\label{QB-eq:local-attain}
 \int\psi\,d\pi_x^q<\infty,\qquad
 \Phi_\psi(x)=\int\psi\,d\pi_x^q-\MCov(\pi_x^q,q)\in\R.
\end{equation}
This assertion needs no nondegeneracy of $q$. Here $\Phi_\psi$ is the infimum in \eqref{QB-eq:Phi}, with competitors
of infinite $\psi$ integral assigned value $+\infty$.
Moreover $\Phi_\psi$ is finite and continuous on $I$, is convex, and has
a nonempty subdifferential at every point of $I$.
\end{theorem}
\begin{proof}
For the normalized minimizing sequence set
\[
 d_n(x)=\int f_n\,d\pi_x^q-\Phi_{f_n}(x)-\MCov(\pi_x^q,q)\ge0.
\]
Its integral is $D_q(f_n)-P_q$, which tends to zero. Pass to a further
subsequence so $d_n(x)\to0$ almost surely. Fix a good $x\in I$, and write
$p_* =\pi_x^q$. Since $\Phi_{f_n}(x)\le f_n(x)$,
\[
 \int f_n\,dp_*\le f_n(x)+\MCov(p_*,q)+d_n(x).
\]
The right side is bounded. The nonnegativity of $f_n$ and
\eqref{QB-eq:boundary-liminf} imply $\int\psi\,dp_*<\infty$.

If $p$ is any finitely supported law in $I$ with mean $x$, then
\[
 \int f_n\,dp_*-\MCov(p_*,q)
 \le\int f_n\,dp-\MCov(p,q)+d_n(x).
\]
Fatou's lemma on the left and uniform convergence on the finite support
on the right give
\begin{equation}\label{QB-eq:competitor}
 \int\psi\,dp_*-\MCov(p_*,q)
 \le\int\psi\,dp-\MCov(p,q).
\end{equation}
Lemma~\ref{QB-lem:recovery} extends this inequality to every finite-cost
competitor with mean $x$. Infinite-cost competitors do not lower the
infimum. This proves \eqref{QB-eq:local-attain}.

Concavity of $p\mapsto\MCov(p,q)$ shows that $\Phi_\psi$ is convex.
It is at most $\psi$ on $I$. It cannot be $-\infty$ at any point $y$ of
$C$: a point $x$ where \eqref{QB-eq:local-attain} holds lies on the open
segment from $y$ to some $z\in I$; convexity and
$\Phi_\psi(z)\le\psi(z)<\infty$ would then force
$\Phi_\psi(x)=-\infty$. Outside $C$, finite-cost competitors do not exist.
Thus $\Phi_\psi$ is proper and finite on $I$. A finite convex function
on an open convex set is continuous and has supporting subgradients
there. Its supporting inequalities hold on the entire domain by
convexity, including its boundary.
\end{proof}

\begin{proposition}[The full relaxed certificate]\label{QB-prop:globalcertificate}
For the potential $\psi$ just constructed,
\[
 \int\MCov(\pi_x,q)\,\mu(dx)
 \le\mathcal E_q(\pi,\psi)\le P_q(\mu,\nu)
 \qquad(\pi\in\mathcal M(\mu,\nu)).
\]
Every optimizer attains equality throughout. In particular,
$\sup_{\pi\in\mathcal M(\mu,\nu)}\mathcal E_q(\pi,\psi)=P_q(\mu,\nu)$.
\end{proposition}
\begin{proof}
We use the same normalized minimizing sequence as above. For each $x\in I$, local uniform convergence tested against finitely supported interior competitors gives
\[
 \limsup_n\Phi_{f_n}(x)
 \le\int\psi\,dp-\MCov(p,q)
\]
for every such competitor $p$ with mean $x$. The recovery lemma makes their infimum equal to $\Phi_\psi(x)$, so
\begin{equation}\label{QB-eq:Phiupper}
 \limsup_n\Phi_{f_n}(x)\le\Phi_\psi(x).
\end{equation}
Now fix any martingale coupling $\pi$. Its conditional laws are carried by $C$. Nonnegativity, the boundary lower bound and \eqref{QB-eq:Phiupper} give
\[
 \liminf_n\left[\int f_n\,d\pi_x-\Phi_{f_n}(x)\right]
 \ge\int\psi\,d\pi_x-\Phi_\psi(x).
\]
Every bracket on the left is at least $\MCov(\pi_x,q)\ge0$, since $q$ is centered. Fatou's lemma therefore yields
\[
 \mathcal E_q(\pi,\psi)\le\liminf_n
 \int\left[\int f_n\,d\pi_x-\Phi_{f_n}(x)\right]\mu(dx)
 =\liminf_n D_q(f_n)=P_q(\mu,\nu).
\]
Because $\Phi_\psi$ is finite on $I$ and the integrand is nonnegative, this also proves conditional finiteness of the $\psi$ integrals for every $\pi$. The lower bound is the defining inequality for $\Phi_\psi$. For an optimizer, conditional attainment gives equality.
\end{proof}

The separate integrals $\int\psi\,d\nu$ and $\int\Phi_\psi\,d\mu$ may be infinite. The conditional difference is well defined and integrable for every coupling. It may depend on that coupling; the proposition bounds its supremum and does not require a coupling-independent difference of global integrals. This is the relaxed-dual distinction used in \cite{BHP}.
\section{One potential for all optimal couplings}\label{QB-sec:common}
\begin{lemma}[Subgradient recovery]\label{QB-lem:subgradient}
Under Theorem~\ref{QB-thm:attainment}, put $v=\psi^*$. There is a Borel
selection $a(x)\in\partial\Phi_\psi(x)$ on $I$ such that, for every good
$x$ and every covariance-maximizing coupling $(W,Y)$ of $q,\pi_x^q$,
\begin{equation}\label{QB-eq:Fenchel}
 \psi(Y)+v(a(x)+W)=\ip{a(x)+W}{Y}\quad\text{almost surely}.
\end{equation}
If $q$ gives no mass to sets of Hausdorff dimension at most $d-1$,
then $Y=\nabla v(a(x)+W)$ almost surely.
\end{lemma}
\begin{proof}
The subdifferential of the finite convex function $\Phi_\psi$ on $I$ has
nonempty closed convex values and a Borel graph. Its minimum-norm element
is a Borel selection. Fix a good $x$ and write $a=a(x)$. For any
square-integrable coupling $(W,Y')$ with first marginal $q$ and finite
$\psi$ integral, let $x'=\E Y'$. Subgradient optimality and the definition
of $\Phi_\psi$ give
\begin{align*}
 \E\{\psi(Y')-\ip{W+a}{Y'}\}
 &\ge \Phi_\psi(x')-\ip{a}{x'}\\
 &\ge \Phi_\psi(x)-\ip{a}{x}
 =\E\{\psi(Y)-\ip{W+a}{Y}\}.
\end{align*}
All terms on the last line are finite by conditional attainment and
Cauchy--Schwarz.

Replace $Y$ by a fixed $b\in I$ on an arbitrary measurable event and
leave it unchanged elsewhere. This is an admissible square-integrable
competitor with finite $\psi$ cost. The preceding inequality therefore
implies
\[
 \psi(Y)-\ip{W+a}{Y}\le \psi(b)-\ip{W+a}{b}\quad\text{almost surely}.
\]
Take the common full-measure event for a countable dense set of $b$ in
$I$. Continuity on $I$ and radial approximation of the boundary imply
\[
 \sup_{b\in I}\{\ip{W+a}{b}-\psi(b)\}
 =\sup_{b\in\R^d}\{\ip{W+a}{b}-\psi(b)\}=v(W+a).
\]
The defining Fenchel inequality gives the reverse inequality at $Y$,
so equality holds. Equivalently, $Y\in\partial v(W+a)$.

Under this additional hypothesis on $q$, the effective domain of $v$
has nonempty interior. Otherwise its affine
hull would have dimension at most $d-1$, contradicting the fact that
$W+a\in\dom v$ almost surely. The boundary of a convex domain and the
nondifferentiability set of a finite convex function in its interior
are contained in Borel sets of Hausdorff dimension at most $d-1$.
The assumption on $q$ therefore makes $v$ differentiable at $W+a$
almost surely. Its subgradient there is the single vector $\nabla v(W+a)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{QB-thm:arbitrary}]
Duality provides a convex minimizing sequence, and Lemma~\ref{QB-lem:compactness} gives one normalized limit $\psi$. For any chosen primal optimizer, the conditional optimality gaps in Theorem~\ref{QB-thm:attainment} have integrals tending to zero. A further subsequence makes these gaps vanish almost surely without changing the local uniform limit. Thus the same $\psi$ gives conditional attainment for every optimizer, even when the exceptional null set depends on the optimizer. Proposition~\ref{QB-prop:globalcertificate} proves the full relaxed certificate.

Set $v=\psi^*$ and choose the minimum-norm Borel selection $a(x)\in\partial\Phi_\psi(x)$ on $I$. For each optimizer $\pi$, choose measurably an optimal covariance coupling of $q$ with each $\pi_x$. Such a selection follows from compactness of the optimal-coupling sets and their Borel graph in $\mathcal P_2$. Its joint law has $W$ independent of $X$. Lemma~\ref{QB-lem:subgradient} gives the common inclusion \eqref{QB-eq:commonrepresentation}.

Under reference nondegeneracy, strict covariance concavity in Lemma~\ref{QB-lem:MCov} gives uniqueness of the primal optimizer. The final part of Lemma~\ref{QB-lem:subgradient} turns the inclusion into the gradient identity \eqref{QB-eq:representation}. A Borel version of the gradient makes the representation joint. Its squared norm integrates to $m_2(\nu)$. If $\alpha=a_\#\mu$, the identity $g(a(x))=x$ proves \eqref{QB-eq:Bass} and shows that $a$ does not identify distinct relevant initial states.

If $\overline{\conv}\supp q=\R^d$, the convex domain of $v$ contains a translate of a $q$-full set. Its closure is all of $\R^d$. The interior of a convex set is the interior of its closure, so $\dom v=\R^d$. If the terminal support is compact, then $C$ is compact and $\psi\ge0$, whence
\[
 v(z)\le\sup_{y\in C}z\cdot y<\infty.
\]
An affine lower bound follows by testing one finite point of $\psi$, proving global finiteness in this case as well. Restoring an uncentered reference translates $a$ and adds the same affine mean term to every primal and relaxed evaluation, so all assertions hold for the original $q$.
\end{proof}

\begin{remark}[The averaged potential]\label{QB-rem:averaged}
For the selected latent points, Fenchel equality gives the absolutely defined integral
\[
 u(a(x)):=\int v(a(x)+w)q(dw)=a(x)\cdot x-\Phi_\psi(x)\in\R.
\]
Conditional integrability follows from $\psi(Y)\in L^1$ and $(a(x)+W)\cdot Y\in L^1$. This establishes the mean identity directly on the selected latent set. It does not assert that $u$ is finite at every point of $\R^d$.
\end{remark}

\section{Exact support and domain criteria}\label{QB-sec:domain}
The necessity argument must allow an arbitrary latent law. The following reduction removes that freedom whenever the conditional terminal mean is fixed.

\begin{lemma}[A one-point start eliminates latent mixing]\label{QB-lem:collapse}
Let $v$ be a finite convex function. Suppose $W\sim q$ is independent of $Z$, $Y\in L^1$, $\E[Y\mid Z]=m$, and $Y\in\partial v(Z+W)$ almost surely. Then there is a deterministic $z_0$ and a coupling of $q$ with $\law(Y)$ supported on
\[
 y\in\partial f(w),\qquad f(w)=v(z_0+w).
\]
No moment assumption on $Z$ is required.
\end{lemma}
\begin{proof}
Disintegrate over $Z=z$. For almost every $z$, the conditional law $\eta_z(dw,dy)$ has first marginal $q$, an integrable terminal coordinate and terminal mean $m$. For two such $z,z'$, couple $\eta_z$ and $\eta_{z'}$ over their common $w$. The supporting-plane gaps
\begin{align*}
 A&=v(z'+w)-v(z+w)-y\cdot(z'-z),\\
 B&=v(z+w)-v(z'+w)-y'\cdot(z-z')
\end{align*}
are nonnegative, and $A+B=(y-y')\cdot(z-z')$. The latter has expectation zero. Thus both gaps vanish, which implies $y\in\partial v(z'+w)$ for $\eta_z$-almost every $(w,y)$. Fubini permits one fixed $z_0$ for almost every conditional law. Averaging those laws gives the required coupling.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{R24-thm:q-Bass-universal}]
The implication \textup{(i)}$\Rightarrow$\textup{(ii)} is the domain argument in Theorem~\ref{QB-thm:arbitrary}. The pair $(\delta_0,\gamma_d)$ is irreducible, so \textup{(ii)} gives \textup{(iii)} with a constant latent variable. Reference nondegeneracy converts the constructed subgradient representation to a gradient representation.

Suppose \textup{(iii)} holds. Lemma~\ref{QB-lem:collapse} gives a coupling of $q,\gamma_d$ on $\partial f$ for a finite convex $f$. Set $h=f^*$. Fenchel equality makes $h$ finite at $\gamma_d$-almost every point. Its convex domain therefore equals $\R^d$. The inverse subgradient relation and almost-everywhere differentiability give $(\nabla h)_\#\gamma_d=q$.

If $\overline{\conv}\supp q\ne\R^d$, separation supplies a unit vector $e$ and $c\in\R$ such that $e\cdot w\ge c$ on $\supp q$. Consequently $e\cdot\nabla h(y)\ge c$ Lebesgue-almost everywhere. Absolute continuity on almost every line parallel to $e$, followed by continuity of $h$, gives $h(y-te)\le h(y)-ct$ for all $y$ and $t\ge0$. For $e\cdot z<c$, biconjugacy then gives
\[
 f(z)\ge z\cdot(y-te)-h(y-te)
 \ge z\cdot y-h(y)+t(c-e\cdot z)\longrightarrow+\infty,
\]
contradicting finiteness. This proves necessity without restricting latent mixing or allocations at reference atoms.
\end{proof}

\begin{theorem}[The exact closed domain for a one-point start]\label{QB-thm:exactdomain}
Let $q,\nu\in\mathcal P_2(\R^d)$, assume $\nu$ is equivalent to Lebesgue measure, and let $m=\int y\,\nu(dy)$. There is a proper lower-semicontinuous convex potential $v$ and a coupling of $W\sim q$, $Y\sim\nu$ satisfying $Y\in\partial v(W)$ and
\begin{equation}\label{QB-eq:exactdomain}
 \overline{\dom v}=D:=\overline{\conv}\supp q,
 \qquad \ri D\subset\dom v\subset D.
\end{equation}
Thus $(\delta_m,\nu)$ has a representation with this exact closed potential domain. A globally finite representation with $W\perp Z$ and $\E[Y\mid Z]=m$, even for an arbitrary latent law, exists if and only if $D=\R^d$. Any second-moment terminal law equivalent to Lebesgue measure can therefore replace $\gamma_d$ as the single test law in Theorem~\ref{R24-thm:q-Bass-universal}, with its own mean in the conditional constraint.
\end{theorem}
\begin{proof}
Brenier's theorem gives a convex potential $h$ with $(\nabla h)_\#\nu=q$. Its domain has full Lebesgue measure and hence equals $\R^d$. Take $Y\sim\nu$, $W=\nabla h(Y)$ and $v=h^*$. Fenchel equality gives $Y\in\partial v(W)$ and makes $v$ finite $q$-almost everywhere. Consequently $D\subset\overline{\dom v}$.

For $z\notin D$, separate $z$ from $D$: choose $e,c$ with $e\cdot w\le c<e\cdot z$ for every $w\in D$. The transport identity and $\nu\sim\mathrm{Leb}$ give $e\cdot\nabla h\le c$ Lebesgue-almost everywhere. Integration along lines yields
$h(y+te)\le h(y)+ct$ for every $y$ and $t\ge0$. Hence
\[
 v(z)\ge z\cdot(y+te)-h(y+te)
 \ge z\cdot y-h(y)+t(e\cdot z-c)\longrightarrow+\infty.
\]
Thus $\dom v\subset D$ and the closures agree. The relative-interior inclusion is the standard relative-interior identity for a convex set and its closure.

If $D=\R^d$, \eqref{QB-eq:exactdomain} makes $v$ finite everywhere. Conversely, a globally finite representation with arbitrary latent mixing reduces by Lemma~\ref{QB-lem:collapse} to a coupling on $\partial f$ for finite $f$. Applying the same inverse-subgradient and separating-line argument to $f^*$ contradicts finiteness of $f$ whenever $D\ne\R^d$.
\end{proof}

\begin{corollary}[Compact references, including atoms]\label{QB-cor:compactatomic}
Let $q\in\mathcal P_2(\R^d)$ have compact support, and let $\nu\in\mathcal P_2(\R^d)$ have mean $m$. A globally finite convex subgradient representation of $(\delta_m,\nu)$ exists if and only if $\nu$ has compact support. There is no affine-span assumption. Necessity permits an arbitrary latent law and randomized allocations at reference atoms.
\end{corollary}
\begin{proof}
Suppose the terminal support is compact. An optimal covariance coupling of $q,\nu$ is supported on a cyclically monotone set $\Gamma$. Fix $(w_0,y_0)\in\Gamma$, and form the cyclic-sum potential
\[
 v(w)=\sup\left\{\sum_{i=0}^{n-1}y_i\cdot(w_{i+1}-w_i)
       +y_n\cdot(w-w_n):(w_i,y_i)\in\Gamma,\ n\ge0\right\}.
\]
Cyclical monotonicity makes each affine term at $w_0$ at most zero, while the term $n=0$ has value zero there. All slopes belong to the compact terminal support, so $v$ is globally finite and Lipschitz. Appending $(w,y)\in\Gamma$ to the defining chains gives $y\in\partial v(w)$. This supplies the representation with constant latent variable. Conversely, Lemma~\ref{QB-lem:collapse} reduces any finite-potential representation to a coupling on $\partial v(z_0+\supp q)$. Subgradients of a finite convex function are uniformly bounded on this compact set. The terminal law therefore has compact support.
\end{proof}

\begin{example}[A bounded reference and a Gaussian target]\label{QB-ex:domain}
Take $q=\operatorname{Unif}[-1,1]$, $\mu=\delta_0$ and $\nu=\gamma_1$. With $\varphi,\Phi$ the standard Gaussian density and distribution function, put
\begin{equation}\label{QB-eq:uniformpotential}
 v(w)=2\left[\varphi(0)-\varphi\!\left(\Phi^{-1}\!\left(\frac{w+1}{2}\right)\right)\right],\qquad |w|<1.
\end{equation}
Its derivative $v'(w)=\Phi^{-1}((w+1)/2)$ sends $q$ to $\gamma_1$. The lower-semicontinuous extension has $v(\pm1)=2\varphi(0)$ and $v=+\infty$ outside $[-1,1]$. Thus its closed effective domain is exactly the reference support, and its slopes diverge at both endpoints. Corollary~\ref{QB-cor:compactatomic} rules out every globally finite representation, even after changing the latent law. All three laws have every finite moment, so moment conditions alone do not ensure the global domain required in Tschiderer's Definition~1.3.
\end{example}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{q-Bass-potential-domain.pdf}
\caption{The exact potential in \eqref{QB-eq:uniformpotential}. Its endpoint values are finite, while its gradient transports a bounded interval onto the full Gaussian support. Extending the potential by $+\infty$ outside the interval preserves convexity and produces the necessary effective domain. The dashed endpoint lines indicate the divergence of the gradient.}\label{QB-fig:domain}
\end{figure}

\section{Integrability and variational optimality}\label{QB-sec:optimality}
The common potential in Theorem~\ref{QB-thm:arbitrary} is obtained from a minimizing sequence, which supplies the full relaxed certificate. A representation supplied independently can be certified by integrability of its latent law. The argument also covers extended potentials and randomized subgradient allocations.

\begin{theorem}[A square-integrable latent law certifies optimality]\label{QB-thm:integrablelatent}
Let $Z,\Xi,Y\in L^2(\R^d)$, assume $\Xi\sim q$ is independent of $Z$, and let $v:\R^d\to(-\infty,+\infty]$ be proper lower-semicontinuous convex with
\[
 Y\in\partial v(Z+\Xi)\quad\text{almost surely}.
\]
Put $X=\E[Y\mid Z]$, $\mu=\law(X)$, $\nu=\law(Y)$ and $\pi=\law(X,Y)$. Then $\pi$ maximizes $P_q(\mu,\nu)$. Moreover, with $\psi=v^*$,
\begin{equation}\label{QB-eq:globalintegrability}
 \psi\in L^1(\nu),\qquad \Phi_\psi\in L^1(\mu),\qquad
 P_q(\mu,\nu)=\int\psi\,d\nu-\int\Phi_\psi\,d\mu.
\end{equation}
Neither irreducibility nor reference nondegeneracy is required. If the latter holds, $\pi$ is the unique optimizer. The same conclusion holds with $Z\in L^1$ when $\nu$ has compact support and $q\in\mathcal P_2$.
\end{theorem}
\begin{proof}
Choose $w_0\in\ri(\dom v)$ and $p_0\in\partial v(w_0)$. Put $W=Z+\Xi$. Fenchel equality and the supporting affine bound for $v$ give
\begin{equation}\label{QB-eq:conjugatesandwich}
 w_0\cdot Y-v(w_0)
 \le\psi(Y)=W\cdot Y-v(W)
 \le W\cdot(Y-p_0)+p_0\cdot w_0-v(w_0).
\end{equation}
Both outer terms are integrable. Therefore $\psi\in L^1(\nu)$ and $v(W)\in L^1$. Consequently
$u(Z):=\E[v(Z+\Xi)\mid Z]$ is integrable, and for almost every $z$ the integral $u(z)=\int v(z+w)q(dw)$ is absolutely defined.

Fix such a $z$ and write $x=\E[Y\mid Z=z]$. For any $p\in\mathcal P_2$ with mean $x$ and finite $\psi$ integral, integrate Fenchel's inequality over an optimal covariance coupling of $p,q$ to obtain
\[
 \int\psi\,dp-\MCov(p,q)\ge z\cdot x-u(z).
\]
For the conditional law $p_z=\law(Y\mid Z=z)$, Fenchel equality gives
$\int\psi\,dp_z-\E[\Xi\cdot Y\mid Z=z]=z\cdot x-u(z)$.
Since its actual covariance is at most $\MCov(p_z,q)$, equality holds in both comparisons. Thus
\begin{equation}\label{QB-eq:latentdual}
 \Phi_\psi(X)=Z\cdot X-u(Z)\quad\text{almost surely}.
\end{equation}
The right-hand side is integrable, proving the second assertion of \eqref{QB-eq:globalintegrability}. Taking expectations of the conditional Fenchel equality gives
\[
 \int\psi\,d\nu-\int\Phi_\psi\,d\mu=\E[\Xi\cdot Y].
\]
The random variable $X$ is measurable with respect to $Z$, so $\Xi$ is independent of $X$. Hence its coupling with $Y$ conditionally on $X$ has covariance at most $\MCov(\pi_X,q)$. Ordinary weak duality now gives
\[
 \int\MCov(\pi_x,q)\mu(dx)
 \le P_q(\mu,\nu)
 \le\int\psi\,d\nu-\int\Phi_\psi\,d\mu
 =\E[\Xi\cdot Y]
 \le\int\MCov(\pi_x,q)\mu(dx).
\]
All quantities are finite, so equality holds throughout. Reference nondegeneracy gives uniqueness by strict covariance concavity.

If the terminal law has compact support and $Z\in L^1$, then $Y$ and $X$ are bounded. Both bounds in \eqref{QB-eq:conjugatesandwich} and the product $Z\cdot X$ remain integrable. Every step of the same proof applies.
\end{proof}

For Gaussian references, the square-integrable and compact-target first-moment criteria are contained in \cite[Proposition~2.2]{BHP}. Theorem~\ref{QB-thm:integrablelatent} permits arbitrary second-moment references, extended effective domains and random allocation within subdifferentials. The theorem makes no claim that global finiteness of a potential, by itself, certifies optimality.

\begin{corollary}[The conditional reference coupling is optimal]\label{QB-cor:conditionalcovariance}
Under Theorem~\ref{QB-thm:integrablelatent}, the conditional law of $(\Xi,Y)$ given $X=x$ is covariance-maximizing between $q$ and $\pi_x$ for $\mu$-almost every $x$. Under reference nondegeneracy it is a deterministic gradient coupling.
\end{corollary}
\begin{proof}
The final two terms in the proof differ by the integral of a nonnegative conditional covariance deficit. Equality forces that deficit to vanish almost surely. Brenier uniqueness supplies the last assertion.
\end{proof}
\section{Interior slack and changes of all marginals}\label{AS-sec:stability}
The results in this section are the interior stability theorems of \cite[Section~11]{Ercan}. Br\"uckerhoff--Juillet show that unrestricted higher-dimensional martingale transport is unstable even under full-support perturbations~\cite{R20-BJ}. Real-line stability is established in~\cite{R20-BP,R20-Wiesel}. The hypothesis below gives an exact interior condition in every finite dimension; it allows both marginals to vary and preserves any prescribed initial coupling.

A perturbation of the terminal law changes both the available conditional means and the mass assigned to each initial state. An interior reserve permits these errors to be corrected together. The reserve used below is an exact measure inequality,
\begin{equation}\label{AS-eq:product}
 s\in\M(\mu,\nu),\qquad s\ge\varepsilon\mu\otimes\nu,
 \qquad\varepsilon>0.
\end{equation}
A bounded finite-rank correction will have zero row mass, the required row mean and exactly the required column marginal. Its positivity comes from~\eqref{AS-eq:product}.

For $1\le p<\infty$ and $\pi=\mu(dx)\pi_x(dy)$, define the two-time adapted Wasserstein distance by
\[
 AW_p(\pi,\pi')^p=\inf_{\xi\in\Pi(\mu,\mu')}
 \int\bigl(|x-x'|^p+W_p(\pi_x,\pi'_{x'})^p\bigr)\,d\xi.
\]
Write $m_p(r)=\int|y|^p\,r(dy)$. Here irreducibility means that for every Borel $A,B$ of positive $\mu$- and $\nu$-mass, some martingale coupling assigns positive mass to $A\times B$.

\begin{theorem}[All-marginal adapted approximation]\label{AS-thm:main}
Let $\mu\cx\nu$ in $\cP_p(\R^d)$, let $\nu$ have full affine span, and suppose $\mu$ is compactly supported and~\eqref{AS-eq:product} holds. In particular these assumptions hold if the pair is irreducible and
\begin{equation}\label{AS-eq:interior}
 \supp\mu\Subset\operatorname{int}\overline{\conv}\supp\nu.
\end{equation}
If $\mu_n\cx\nu_n$ and $W_p(\mu_n,\mu)+W_p(\nu_n,\nu)\to0$, then, for every $\pi\in\M(\mu,\nu)$ and every prescribed $\xi_n\in\Pi(\mu,\mu_n)$ with $\int|x-x'|^p\,d\xi_n\to0$, there are $\pi_n\in\M(\mu_n,\nu_n)$ such that
\begin{equation}\label{AS-eq:prescribed}
 \int W_p(\pi_x,(\pi_n)_{x'})^p\,\xi_n(dx,dx')\longrightarrow0.
\end{equation}
Thus $AW_p(\pi_n,\pi)\to0$, with both marginals and every conditional mean exact at each $n$. The approximating pairs may be reducible and have unbounded supports.
\end{theorem}

\begin{lemma}[Outward dilation and an exact product component]\label{AS-lem:product}
If $m$ is the common mean and $0<\varepsilon<1$, condition~\eqref{AS-eq:product} is equivalent to
\begin{equation}\label{AS-eq:dilation}
 \left(x\mapsto m+\frac{x-m}{1-\varepsilon}\right)_\#\mu\cx\nu.
\end{equation}
An irreducible pair satisfying~\eqref{AS-eq:interior} has this property for some $\varepsilon>0$.
\end{lemma}
\begin{proof}
Subtract $\varepsilon\mu\otimes\nu$ from $s$ and divide by $1-\varepsilon$. The remaining kernel has conditional mean $m+(x-m)/(1-\varepsilon)$; relabeling proves one direction. Conversely, pull a martingale for~\eqref{AS-eq:dilation} back to $x$ and mix its kernel with $\nu$ in proportions $1-\varepsilon,\varepsilon$.

We prove that the geometric hypotheses allow a small outward dilation. Write $U=\operatorname{int}\overline{\conv}\supp\nu$. On every compact $L\Subset U$, nonnegative convex functions satisfy
\begin{equation}\label{AS-eq:localconvex}
 \sup_L f\le C_L\int f\,d\nu.
\end{equation}
Indeed finitely many support points surround a neighborhood of $L$. Choose small positive-mass balls around them whose arbitrary representative points still surround $L$. The integral bound guarantees a point of bounded $f$ in each ball, and convexity bounds $f$ inside their convex hull. Applying this on a larger compact set also bounds the local Lipschitz constant.

There is a uniform $\delta>0$ such that
\begin{equation}\label{AS-eq:Jensen}
 \int f\,d\mu\le(1-\delta)\int f\,d\nu
 \quad(f\ge0\text{ convex},\ f(m)=0).
\end{equation}
Otherwise normalize $\int f_n\,d\nu=1$ and take a locally uniform convex limit using~\eqref{AS-eq:localconvex}. Compact initial support gives $\int f\,d\mu=1$. Extend $f$ closed-convexly to the terminal convex hull. The radial inequality
$f_n(y)\ge t^{-1}f_n(m+t(y-m))$, $t<1$, and Fatou give $\int f\,d\nu\le1$. Jensen gives equality. Choose bounded subgradients $a(x)$ on the compact initial support. Every martingale must then avoid the positive set of
$D(x,y)=f(y)-f(x)-a(x)\cdot(y-x)$.
If $f$ is not affine on $U$, this set has positive product mass and contains a positive-mass Borel rectangle: bound $y$, fix a positive rational gap, and partition the coefficients $(a(x),f(x)-a(x)\cdot x)$ into sufficiently small boxes. Irreducibility excludes such a rectangle. Thus $f$ is affine; nonnegativity and $f(m)=0$ force $f=0$, a contradiction.

Choose a compact neighborhood of $\conv\supp\mu$ inside $U$. By~\eqref{AS-eq:localconvex}, dilation by $1+\theta$ changes each normalized integral against $\mu$ by at most $C\theta\int f\,d\nu$. Taking $C\theta<\delta$ in~\eqref{AS-eq:Jensen}, and subtracting an affine support at $m$ from a general convex test, proves~\eqref{AS-eq:dilation} for $\varepsilon=\theta/(1+\theta)$ by Strassen's criterion.
\end{proof}

The interior step cannot be replaced by~\eqref{AS-eq:Jensen} alone. For $\nu=(\delta_{-1}+\delta_1)/2$ and $\mu=(1-\delta)\nu+\delta\delta_0$, that gap holds, but each initial endpoint forces the identical terminal endpoint and precludes~\eqref{AS-eq:product}.

\begin{proof}[Proof of Theorem~\ref{AS-thm:main}]
\emph{A positive finite-rank kernel.}
Choose a bounded measurable vector $h$ with $\int h\,d\nu=0$ and
\[
 C=\int y h(y)^{\mathsf T}\,\nu(dy)\quad\text{invertible}.
\]
One can take $h(y)=(y-m)\mathbf1_{\{|y-m|\le R\}}-\int(z-m)\mathbf1_{\{|z-m|\le R\}}\,\nu(dz)$. Then $C$ is a truncated second-moment matrix and is positive definite for large finite $R$. The truncation keeps $h$ bounded; this construction uses only a first moment.

Mix $\pi$ with a small amount $\tau s$ of~\eqref{AS-eq:product}. Average the resulting terminal kernels over a finite partition into small continuity cells $C_i$, with weights $w_i>0$ and barycenters $b_i$. Their densities $r_i$ relative to $\nu$ satisfy
\[
 \tau\varepsilon\le r_i\le w_i^{-1},\quad
 \int r_i\,d\nu=1,\quad \int y r_i(y)\,\nu(dy)=b_i,
 \quad\sum_iw_i r_i=1.
\]
For $x\in C_i$ put
\begin{equation}\label{AS-eq:regular}
 k(x,y)=r_i(y)+h(y)^{\mathsf T}C^{-1}(x-b_i).
\end{equation}
The added term has zero mass, mean $x-b_i$ and zero column integral. A sufficiently small cell diameter preserves a uniform positive lower bound. Thus $k$ is a bounded, positive martingale density with both prescribed marginals.

These kernels approximate $\pi$ in $\int W_p^p\,d\mu$. Refining continuity partitions generate the initial sigma-field, so conditional expectations of a countable determining family of tests and of $|Y|^p$ converge. Their averaged terminal law is $\nu$, which ensures uniform integrability. The added density in~\eqref{AS-eq:regular} tends uniformly to zero as the mesh decreases, and a common-part coupling gives
\begin{equation}\label{AS-eq:commonpart}
 W_p(a\nu,b\nu)^p\le2^{p-1}\int|y|^p|a(y)-b(y)|\,\nu(dy).
\end{equation}
Finally let $\tau\downarrow0$. Fix one such regular kernel while perturbing the marginals.

\emph{Exceptional rows.}
Let $G$ be the bounded union of the positive-mass cells, chosen with $\mu(\partial G)=0$ and $\mu(G)=1$. Take any $\eta_n\in\M(\mu_n,\nu_n)$, put $a_n=\mu_n(G)$, and normalize its restriction to these rows. Its marginals $\widetilde\mu_n,\widetilde\nu_n$ converge in $W_p$ to $\mu,\nu$. Indeed $a_n\to1$; the removed terminal submeasure is dominated by $\nu_n$, has vanishing mass, and has vanishing $p$-moment by uniform integrability. Outside $G$ we will keep $\eta_n$ unchanged.

\emph{Move the functions and correct all constraints.}
Couple $Y\sim\nu$ and $Z\sim\widetilde\nu_n$ by $\beta_n$ with $\E|Y-Z|^p\to0$. Define
\begin{align*}
 r_i^n(z)&=\E[r_i(Y)\mid Z=z],& h_n(z)&=\E[h(Y)\mid Z=z],\\
 b_i^n&=\int z r_i^n(z)\,d\widetilde\nu_n,&
 C_n&=\int z h_n(z)^{\mathsf T}\,d\widetilde\nu_n.
\end{align*}
The density bounds survive, $\int h_n\,d\widetilde\nu_n=0$, $\sum_iw_i r_i^n=1$, and boundedness of $r_i,h$ gives $b_i^n\to b_i$, $C_n\to C$. Write $w_i^n=\widetilde\mu_n(C_i)$ and $m_n$ for the common normalized mean. Set
\begin{align}
 d_n(z)&=\sum_iw_i^n r_i^n(z)-1+
 h_n(z)^{\mathsf T}C_n^{-1}\left(m_n-\sum_iw_i^n b_i^n\right),\label{AS-eq:column}\\
 k_n(x',z)&=r_i^n(z)+h_n(z)^{\mathsf T}C_n^{-1}(x'-b_i^n)-d_n(z),
 \qquad x'\in C_i.\label{AS-eq:correction}
\end{align}
The column error $d_n$ has zero mass and first moment, and $\|d_n\|_\infty\to0$. Direct integration gives
\begin{equation}\label{AS-eq:identities}
 \int k_n(x',z)\,d\widetilde\nu_n=1,\qquad
 \int z k_n(x',z)\,d\widetilde\nu_n=x',\qquad
 \int k_n(x',z)\,d\widetilde\mu_n=1.
\end{equation}
The fixed small mesh and the original positive lower bound make $k_n$ positive for large $n$; its upper bounds are uniform. Use $k_n\widetilde\nu_n$ on $G$ and restore $\eta_n$ on the exceptional rows. This defines the required exact martingale marginals.

\emph{Respect the prescribed initial coupling.}
Under $\xi_n$, cell mismatches have probability tending to zero, because the cells are continuity sets. On a common cell, transporting $k(X,\cdot)\nu$ through $\beta_n$ costs at most a fixed multiple of $\int|y-z|^p\,d\beta_n$. Its transported density differs from~\eqref{AS-eq:correction} by
\[
 h_n(z)^{\mathsf T}
 \bigl[C_n^{-1}(X'-b_i^n)-C^{-1}(X-b_i)\bigr]-d_n(z).
\]
Its supremum is at most $C'|X-X'|+o(1)$ on these bounded cells. Equation~\eqref{AS-eq:commonpart} makes its integrated transport cost vanish. On mismatched good cells the uniform density bounds control the conditional moments. On exceptional rows the removed terminal moment tends to zero. Hence~\eqref{AS-eq:prescribed} holds for the fixed regular kernel. A diagonal choice over the regularization, using the $L^p$ triangle inequality, proves it for $\pi$.
\end{proof}

\subsection{Histories, feasible sets and optimization}
The prescribed coupling in~\eqref{AS-eq:prescribed} allows an already coupled past to remain unchanged. The correction uses the current mean as one observable of that past; it does not require the transition to be Markovian.

\begin{corollary}[History-indexed kernels and finite horizons]\label{AS-cor:history}
Let $H\sim\alpha$, $H_n\sim\alpha_n$ take values in a Polish space, and let $g,g_n$ be measurable $\R^d$-valued observables. Suppose a prescribed coupling satisfies
\[
 \E[d(H,H_n)^p+|g(H)-g_n(H_n)|^p]\to0.
\]
If $g_\#\alpha,\nu$ satisfy Theorem~\ref{AS-thm:main}, $\nu_n\to\nu$ in $W_p$, and $(g_n)_\#\alpha_n\cx\nu_n$, then every terminal kernel $\pi_h$ of mean $g(h)$ and marginal $\nu$ admits kernels $\pi^n_{h'}$ of mean $g_n(h')$ and marginal $\nu_n$ with $\E W_p^p(\pi_H,\pi^n_{H_n})\to0$.

Consequently, if each adjacent pair of $\boldsymbol\mu=(\mu_0,\ldots,\mu_T)$ satisfies Theorem~\ref{AS-thm:main} and $\mu_t^n\to\mu_t$ in $W_p$ with $\mu_t^n\cx\mu_{t+1}^n$, every martingale law $P$ with these one-time marginals has approximants $P_n$ with marginals $\boldsymbol\mu^n$ and $AW_p(P_n,P)\to0$. Here pathwise $AW_p$ minimizes the sum of coordinate $p$-costs over bicausal couplings. No Markov hypothesis is imposed.
\end{corollary}
\begin{proof}
Lift the input to $(H,g(H))$. A product-minorized martingale kernel lifts by depending only on $g(H)$. Average on finite continuity partitions of this lifted space which generate its sigma-field and have small $g$-diameter. Formulas~\eqref{AS-eq:regular}--\eqref{AS-eq:identities} apply with $x=g(h)$, $x'=g_n(h')$ and $b_i$ the cell average of $g$. A feasible exceptional-row kernel is obtained from any martingale for $(g_n)_\#\alpha_n,\nu_n$. The same estimates prove the first assertion. For the second, couple the initial states and apply the first assertion successively to the entire coupled histories, taking $g$ to be their last coordinate. Measurable conditional optimal couplings extend the past coupling. Each of their marginals depends only on its own history, so the extension is bicausal. Induction over the fixed finite horizon proves convergence.
\end{proof}

For optimizer convergence, the conditional law must be retained through the limit. Nearby initial points can carry different terminal kernels even when their joint laws converge. Record the kernel as a random measure:
\[
 \Lambda_n(dx,dr)=\mu_n(dx)\delta_{\pi_x^n}(dr).
\]
A limit may have the form $\mu(dx)\Lambda_x(dr)$, with several kernels $r$ at the same $x$. Its averaged kernel $\bar r_x=\int r\,\Lambda_x(dr)$ still has mean $x$ and retains the terminal marginal. A concave objective improves when this unresolved choice is averaged; strict concavity makes the improvement strict whenever $\Lambda_x$ is nonconstant. Convergence of the optimal values therefore forces the limiting random kernel to be a point mass. The lemma proves this implication and then upgrades it to convergence along any prescribed initial coupling.
\begin{lemma}[Limits of conditional kernels]\label{AS-lem:lift}
Suppose $\nu_n\to\nu$ in $W_p$ and the laws $\Lambda_n$ on $\R^d\times\cP_p(\R^d)$ have first marginals converging in $W_p$ to $\mu$ and averaged second components $\nu_n$. They are tight with uniformly integrable $p$-moments for the product Wasserstein metric. If
$\int|\bary(r)-x|^p\,\Lambda_n(dx,dr)\to0$, every limit $\mu(dx)\Lambda_x(dr)$ has $\bary(r)=x$ and averaged terminal law $\nu$. Its barycentric kernel $\bar r_x=\int r\,\Lambda_x(dr)$ is a martingale kernel. If a continuous concave objective with marginally controlled $p$-growth attains its limiting maximum only at $\pi^*$ and is strictly concave in $r$, every asymptotically maximizing sequence with convergent values has limit $\mu(dx)\delta_{\pi_x^*}(dr)$. For graph laws $\Lambda_n=\mu_n(dx)\delta_{\pi_x^n}(dr)$, the conditional kernels converge in integrated $W_p^p$ along any prescribed initial coupling of vanishing $p$-cost.
\end{lemma}
\begin{proof}
Uniform terminal tails and Markov's inequality, applied at a sequence of radii with summable tail bounds, confine the random measures to $W_p$-compact sets with arbitrarily high probability. A superlinear convex function integrable uniformly against $|Y|^p$ and conditional Jensen give uniform integrability of $m_p(r)$. Barycenters and bounded terminal tests pass to the limit. Write $\mathcal J_x(r)$ for the limiting objective at $x$. Concavity gives
\[
 \int\!\int\mathcal J_x(r)\,\Lambda_x(dr)\,\mu(dx)
 \le\int\mathcal J_x(\bar r_x)\,\mu(dx)
 \le\sup_{\pi\in\M(\mu,\nu)}\int\mathcal J_x(\pi_x)\,\mu(dx).
\]
The left side is the limiting optimal value by the growth and uniform-integrability assumptions. Both inequalities are therefore equalities. To see why the first equality forces a point mass, partition any nonconstant random kernel using a bounded continuous terminal test. Its conditional barycenters on the two parts are distinct, and strict two-point concavity makes the first inequality strict. Thus $\Lambda_x=\delta_{\bar r_x}$ almost everywhere; uniqueness of the optimizer gives $\bar r_x=\pi_x^*$. Restrict $x\mapsto\pi_x^*$ to compact Lusin sets. Graph convergence and convergence of the coupled initial states then imply conditional convergence in probability along any prescribed coupling. The uniform moment bound upgrades this to integrated $W_p^p$.
\end{proof}

\begin{corollary}[Feasible sets and continuous or weak costs]\label{AS-cor:optimization}
Under the finite-horizon hypotheses of Corollary~\ref{AS-cor:history}, the full sets of martingale laws converge in ordinary path-space $W_p$ Hausdorff distance. Minima and maxima of every continuous path cost bounded in absolute value by $C(1+\sum_t|x_t|^p)$ converge; subsequential limits of optimizers are optimal.
For the two-time hypotheses, if $C(x,r)$ is continuous, convex in $r$, and
\[
 |C(x,r)|\le A(1+|x|^p+m_p(r)),
\]
then $\inf_{\pi\in\M(\mu_n,\nu_n)}\int C(x,\pi_x)\,\mu_n(dx)$ converges to the corresponding infimum at $(\mu,\nu)$. The assertion for suprema holds for concave $C$.
\end{corollary}
\begin{proof}
The finitely many marginal sequences give compactness in ordinary $W_p$ and close the martingale equations. This proves the upper Hausdorff inclusion; adapted lower approximation and a finite covering of the compact limiting feasible set prove the lower inclusion. Uniform integrability passes continuous costs to the limit. For weak costs, Theorem~\ref{AS-thm:main} gives the upper value bound for the infimum. Lemma~\ref{AS-lem:lift} gives a limit of nearly minimizing kernels; averaging them and applying convexity gives the lower bound. Negate the cost for the concave case.
\end{proof}

\begin{corollary}[Simultaneous stability of endpoints and reference]\label{AS-cor:three-laws}
Under Theorem~\ref{AS-thm:main} with $p=2$, let also $q_n\to q$ in $W_2$, with $q$ absolutely continuous. The values
\[
 P_{q_n}(\mu_n,\nu_n)=\sup_{\pi\in\M(\mu_n,\nu_n)}
 \int\MCov(\pi_x,q_n)\,\mu_n(dx)
\]
converge to $P_q(\mu,\nu)$, where $\MCov(r,q)$ is the largest expected inner product over couplings of $r,q$. Every asymptotically optimal sequence converges to the unique limiting optimizer in $AW_2$, and satisfies~\eqref{AS-eq:prescribed} along every prescribed converging initial coupling. The approximating references may be atomic. These conclusions also hold at $(\mu,(m+c(\,\cdot-m))_\#\nu)$ for any compactly supported $\mu\cx\nu$, full-span $\nu\in\cP_2$ and $c>1$.
\end{corollary}
\begin{proof}
Maximal covariance is continuous in $W_2$, with
\[
 |\MCov(r,q_n)-\MCov(r,q)|\le\sqrt{m_2(r)}W_2(q_n,q).
\]
For strict concavity, let $r_0\ne r_1$ and choose their optimal transports $T_0,T_1$ from the absolutely continuous law $q$. For $0<t<1$, mixing the two transport plans is feasible from $q$ to $tr_0+(1-t)r_1$, so
\[
 \MCov(tr_0+(1-t)r_1,q)
 \ge t\MCov(r_0,q)+(1-t)\MCov(r_1,q).
\]
Equality would make this mixed plan optimal. Brenier uniqueness says that the optimal plan from $q$ is a map, whereas the mixed plan chooses between $T_0$ and $T_1$ at each source point. It can be a map only if $T_0=T_1$ $q$-almost everywhere, which would give $r_0=r_1$. Hence the inequality is strict. Theorem~\ref{AS-thm:main} gives the lower value bound; Lemma~\ref{AS-lem:lift} gives the upper bound and rules out every nontrivial limiting mixture. Its graph conclusion is precisely the asserted convergence of conditional kernels. For inflation, mix the dilated terminal kernel of any martingale from $\mu$ to $\nu$ with the independent inflated terminal law in proportions $1/c,1-1/c$. Its conditional mean is $x$ and it has the required product component.
\end{proof}

\begin{example}[Adapted upper Hausdorff convergence fails]\label{AS-ex:upper}
Let $\mu=\delta_0$, $A=(\delta_{-1}+\delta_1)/2$, $B=(\delta_{-2}+\delta_2)/2$, $\nu=(A+B)/2$, and $\mu_n=(\delta_{-1/n}+\delta_{1/n})/2$. For $n\ge2$, set
\[
 K_-^n=(1-n^{-1})A+n^{-1}B+\frac{\delta_{-2}-\delta_2}{4n},
 \qquad K_+^n=n^{-1}A+(1-n^{-1})B-\frac{\delta_{-2}-\delta_2}{4n}.
\]
These probabilities have means $-1/n,1/n$ and average $\nu$. They define martingales $\pi_n$ with the perturbed marginals, although the limiting pair is irreducible and strictly interior. Its unique martingale has kernel $\nu$, while
\[
 AW_p(\pi_n,\delta_0\otimes\nu)^p
 =n^{-p}+\tfrac12\bigl(W_p(K_-^n,\nu)^p+W_p(K_+^n,\nu)^p\bigr)
 \longrightarrow\tfrac12\bigl(W_p(A,\nu)^p+W_p(B,\nu)^p\bigr)=\tfrac12.
\]
The last equality follows from the one-dimensional quantile coupling: each of $A$ and $B$ moves exactly half its mass through distance one to reach $\nu$. The two starting points coalesce, while the choice between $A$ and $B$ survives in the conditional law. For the standard Gaussian driver this choice has an explicit positive objective cost. Write $\varphi,\Phi$ for its density and distribution function, and let $z=\Phi^{-1}(3/4)$. Monotone transport gives
\[
 \MCov(A,\gamma_1)=2\varphi(0),\qquad
 \MCov(B,\gamma_1)=4\varphi(0),\qquad
 \MCov(\nu,\gamma_1)=2\varphi(0)+2\varphi(z).
\]
Indeed the transport to $\nu$ takes values $-2,-1,1,2$ on the four Gaussian quartiles. Continuity of maximal covariance therefore yields
\[
 P_{\gamma_1}(\delta_0,\nu)
 -\lim_{n\to\infty}\tfrac12\{\MCov(K_-^n,\gamma_1)+\MCov(K_+^n,\gamma_1)\}
 =2\varphi(z)-\varphi(0)>0.
\]
These feasible martingales stay a fixed amount below the limiting optimum. Approximate optimizers cannot retain their unresolved kernel choice. Every limiting martingale has adapted approximants, while ordinary Hausdorff convergence and adapted lower approximation remain distinct from adapted upper Hausdorff convergence.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.82cm,y=3.15cm,font=\small]
\begin{scope}[xshift=-4.5cm]
 \node[align=center] at (0,.9) {$A=\frac12(\delta_{-1}+\delta_1)$\\left conditional limit};
 \draw[Ink,->] (-2.45,0)--(2.5,0);
 \foreach \x in {-2,-1,1,2}{\draw[Ink] (\x,-.016)--(\x,.016);\node[below] at (\x,-.02){$\x$};}
 \foreach \x in {-1,1}{\draw[Teal,line width=2.6pt] (\x,0)--(\x,.5);\fill[Teal] (\x,.5) circle (1.7pt);\node[above] at (\x,.51){$\frac12$};}
 \node[align=center] at (0,-.28) {$W_p(A,\nu)^p=\frac12$};
\end{scope}
\begin{scope}
 \node[align=center] at (0,.9) {$\nu=\frac12(A+B)$\\merged initial state};
 \draw[Ink,->] (-2.45,0)--(2.5,0);
 \foreach \x in {-2,-1,1,2}{\draw[Ink] (\x,-.016)--(\x,.016);\node[below] at (\x,-.02){$\x$};}
 \foreach \x in {-2,-1,1,2}{\draw[Amber,line width=2.6pt] (\x,0)--(\x,.25);\fill[Amber] (\x,.25) circle (1.7pt);\node[above] at (\x,.26){$\frac14$};}
 \node[align=center] at (0,-.28) {$\mu_n\longrightarrow\delta_0$};
\end{scope}
\begin{scope}[xshift=4.5cm]
 \node[align=center] at (0,.9) {$B=\frac12(\delta_{-2}+\delta_2)$\\right conditional limit};
 \draw[Ink,->] (-2.45,0)--(2.5,0);
 \foreach \x in {-2,-1,1,2}{\draw[Ink] (\x,-.016)--(\x,.016);\node[below] at (\x,-.02){$\x$};}
 \foreach \x in {-2,2}{\draw[Blue,line width=2.6pt] (\x,0)--(\x,.5);\fill[Blue] (\x,.5) circle (1.7pt);\node[above] at (\x,.51){$\frac12$};}
 \node[align=center] at (0,-.28) {$W_p(B,\nu)^p=\frac12$};
\end{scope}
\end{tikzpicture}
\caption{The exact conditional laws in Example~\ref{AS-ex:upper}. As the initial atoms merge, their two terminal kernels approach $A$ and $B$ separately, while the limiting martingale has kernel $\nu=(A+B)/2$. Consequently $AW_p^p\to1/2$ for every finite $p\ge1$. The same example has a strictly positive Gaussian covariance deficit, which excludes it from the near-optimal sequences covered by Corollary~\ref{AS-cor:three-laws}. The bars show the masses at the four terminal points.}
\label{QB-fig:adaptedobstruction}
\end{figure}

\end{document}